\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdftitle={Exact synchronization of continued fractions at different digit times},pdfauthor={Tuomas Peronvuo}}
\newtheorem{thm}{Theorem}

\newtheorem{lem}[thm]{Lemma}

\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\title{Exact synchronization of continued fractions\\at different digit times\\[3pt]
\large A full lattice, a Gaussian local law and a recurrence test}
\author{Tuomas Peronvuo}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
For distinct integer multipliers at least two we study when, after removing digits, the remaining continued fractions satisfy all their original multiplication relations exactly. A six-digit construction gives the full lattice of length changes for every finite list. We obtain a joint Gaussian local law, an explicit density, a Brownian limit and a necessary and sufficient capacity test for any deterministic set of times and offsets in the diffusive range. With $d\ge3$ multipliers and a clock tolerance of order $\sqrt n/(\log n)^\beta$, exact synchronizations occur infinitely often almost surely precisely for $\beta\le1/(d-2)$. This threshold persists around prescribed moving offsets with a square-root modulus of continuity.
\end{abstract}

\section{What counts as synchronization}

Write $Tz=\{1/z\}$ for the Gauss map, which removes the first continued-fraction digit. Let $\lambda$ be Lebesgue probability on $(0,1)$. Fix any $d\ge1$ distinct integers $m_1,\ldots,m_d\ge2$ and set
\[
 b=\max_i m_i,\qquad M=\operatorname{lcm}_i m_i,\qquad B=(0,1/b).
\]
We write $\lambda_B$ for normalized length on $B$. Exclude rational and quadratic irrational inputs, a countable set. For $n\ge1$ and $v\in\Z^d$ put
\[
 E_n(v)=\{x:T^{n+2v_i}\{m_i x\}=m_i T^n x \text{ for every }i\}.
\]
An event with a nonpositive output depth is empty. The products on the right are ordinary real products. Hence $T^n x\in B$ is necessary. A change by an odd number of digits in any coordinate is impossible, as proved in Section~\ref{words}. At a given input depth at most one vector works.

\begin{thm}[Local law]\label{main}
There is a positive definite $d$ by $d$ matrix $\Sigma$ such that, uniformly in $v\in\Z^d$,
\begin{equation}\label{point}
 \lambda(E_n(v))=
 \frac{\rho}{(\pi n)^{d/2}\sqrt{\det\Sigma}}\,
       e^{-v^{\mathsf T}\Sigma^{-1}v/n}
       +O(n^{-(d+1)/2}),\qquad
 \rho=\frac{\log_2(1+1/b)}{M\prod_{p\mid M}(1+1/p)} .
\end{equation}
The product is over prime divisors. The same formula holds for $\lambda_B$ and for $\lambda$ conditioned on any fixed finite initial digit word, with the error constant allowed to depend on that word. The probability that any offset works tends to $\rho$. Given that one works, $v/\sqrt n$ converges in law to the centered Gaussian with covariance $\Sigma/2$.
\end{thm}

The matrix is given by the cycle formula in Section~\ref{loc}. All constants may depend on the fixed multipliers. There is no uniformity claim for increasing $d$ or $M$.

\begin{thm}[How many digits of adjustment suffice]\label{tube}
Let $c(n)\in\Z^d$ be a deterministic sequence. For $d=1,2$ and $\|c(n)\|_\infty=O(\sqrt n)$, almost every $x$ belongs to $E_n(c(n))$ infinitely often. For $d\ge3$ assume
\[
     \|c(n)-c(k)\|_\infty\le A\sqrt{|n-k|}
\]
for a fixed $A$. Let $r_n$ be nondecreasing nonnegative integers with $r_n\le\sqrt n$. For almost every $x$ there are infinitely many $n$ admitting a $v$ with $x\in E_n(v)$ and $\|v-c(n)\|_\infty\le r_n$ if and only if
\begin{equation}\label{series}
             \sum_{j\ge1}
       \left(\frac{1+r_{2^j}}{2^{j/2}}\right)^{d-2}=\infty .
\end{equation}
\end{thm}

Taking $c=0$ and $r_n=0$ gives exact returns at equal depths infinitely often for one or two multipliers and only finitely often for three or more. At $d\ge3$ take $r_n=\lfloor\sqrt n/(\log n)^\beta\rfloor$ with $\beta\ge0$, ignoring finitely many initial terms. The series gives the inclusive threshold $\beta=1/(d-2)$. For example, for $x,2x,3x,4x$ the choice $\beta=1$ allows infinitely many synchronizations and every fixed $\beta>1$ permits only finitely many. Only the numbers of digits removed vary. The identities of real tails remain exact.

Theorem~\ref{paths} below identifies the almost sure density of admissible times and the Brownian limit of the offsets. Theorem~\ref{capthm} treats arbitrary prescribed sets of time and offset pairs with offsets of order at most $\sqrt n$. All almost sure assertions fix the deterministic test before choosing $x$. This paper extends the equal-depth recurrence framework of \cite{E}, which also studies normalized counts and upper envelopes in dimensions one and two. The proof here is self-contained and includes all required probability estimates in full.

\paragraph{Relation to earlier work.}
The exponent $d-2$ is familiar from the escape test of Dvoretzky and Erd\H{o}s \cite{DE}. A path limit alone does not control exact lattice hits in shrinking windows. Here we prove the needed local and conditional estimates for arithmetic synchronization times. For related methods see Comets, Fern\'andez and Ferrari \cite{CFF} on regenerative constructions and Benjamini, Pemantle and Peres \cite{BPP} on capacity estimates for hitting. For equidistribution of convergent matrices modulo a fixed integer see Borda \cite{Borda}. The offset vector here records differences of actual digit lengths.

\section{Words and exact returns}\label{words}

Put
\[
 T_a=\begin{pmatrix}0&1\\1&a\end{pmatrix},\quad
 B_m=\operatorname{diag}(m,1),\quad
 U_x=\begin{pmatrix}1&x\\0&1\end{pmatrix},\quad V_x=U_x^{\mathsf T}.
\]
The matrix of a word $w=(a_1,\ldots,a_k)$ of positive digits is
\[
 P(w)=T_{a_1}\cdots T_{a_k}=\begin{pmatrix}p_-&p\\q_-&q\end{pmatrix}.
\]
Its action on $(0,1)$ gives the cylinder, denoted by $[w]$. Its denominator is $q=q_k$. The empty word gives the identity, with $q_0=1$. The matrix determines the word. Indeed $p/q$ determines the two possible finite expansions in the interior, and the determinant sign selects one. The cases $0$ and $1$ are immediate. For an interior reduced fraction, $0<q_-<q$ and the determinant sign determine $q_-$ uniquely modulo $q$ and then $p_-$ uniquely.

If the input and output prefixes at a synchronization are $w$ of length $n$ and words of lengths $l_i$ with matrices $Q_i$, set $k_i=\lfloor m_i x\rfloor$. Then
\begin{equation}\label{eqword}
             Q_i=U_{-k_i} B_{m_i}P(w)B_{m_i}^{-1}.
\end{equation}
Indeed, the projective maps of the input tail agree at a nonquadratic point, so they agree identically. Equality of determinant signs forces $l_i\equiv n\bmod 2$. The determinants then agree and positive lower right entries fix the scalar. In particular $M\mid q_-$ is necessary.

Conversely, if $M\mid q_-$, then $q>1$ and $q$ is coprime to every $m_i$. In fact $q_-\ge M$ and $q>q_-$. For $m=m_i$ let $k=\lfloor mp/q\rfloor$. Then
\begin{equation}\label{join}
 U_{-k}B_mP(w)B_m^{-1}
  =\begin{pmatrix}p_- - k q_-/m & mp-kq\\ q_-/m&q\end{pmatrix}.
\end{equation}
Its second column represents an interior reduced fraction, and its preceding denominator lies strictly between $0$ and $q$. By the determinant criterion this is a word matrix. Throughout $P(w)B$ the output tail $m T^n x$ lies in $(0,1)$, so the integer part and the identity hold. We have proved the disjoint union
\begin{equation}\label{union}
          \bigcup_{v\in\Z^d} E_n(v)
              =\{M\mid q_{n-1},\quad T^nx\in B\}.
\end{equation}
All decisions at earlier times are fixed by the input through digit $n$, since membership in $B$ amounts to a next digit at least $b$.

An even prefix of residue $I$ modulo $M$ followed by a digit at least $b$ gives such a synchronization. If the prefix itself begins with a digit at least $b$, its $k$ in \eqref{join} is zero. Such segments concatenate with additive output lengths whenever their end is a synchronization.

Call an even nonempty word with residue $I$ modulo $M$ and first digit at least $b$ a loop. Write $\ell_m(w)$ for the length of the word with matrix $B_mP(w)B_m^{-1}$ and define
\[
 D(w)=(\ell_{m_i}(w)-|w|)_{1\le i\le d},\qquad
 \Lambda=\langle D(w):w\text{ a loop}\rangle_{\mathbb Z}\ \subseteq (2\mathbb Z)^d .
\]
This vector adds under concatenation. The loop $(M,M)$ has zero vector since it gives the word $(M/m,mM)$ for each multiplier.

\section{The lattice of all length changes}\label{rank}

\begin{lem}\label{ranklem}
For every finite list as above, $\Lambda=2\Z^d$. For each coordinate, four loops of input length six suffice to express twice its unit vector as an integer combination.
\end{lem}
\begin{proof}
Every nonnegative integral matrix of determinant one factors uniquely as a word in $U=U_1$ and $V=V_1$. Indeed the columns are comparable entrywise except at the identity. If the upper entry in the first exceeds that in the second and the lower one is smaller, the determinant is at least the sum of those two smaller entries plus one, forcing the identity. The opposite strict crossing gives negative determinant. Subtract the smaller column from the larger to peel off the forced last letter. The entry sum strictly decreases. Rows give the analogous first-letter test. Let $\ell$ count maximal runs of equal letters. Since $T_aT_b=V_aU_b$, a product starting with $V$ and ending with $U$ is a continued-fraction word of even digit length $\ell$.

For $1\le s,t\le M$ set
\[
  A_s=V_{2M-s}U_M V_s,\qquad C_t=V_t U_M V_{2M-t}U_M .
\]
Each is $I$ modulo $M$. The product gives the six digits
\[
                  (2M-s,M,s+t,M,2M-t,M).
\]
Its first digit is at least $M$, so it is a loop. Fix $m=m_i$ and put $D^*=B_m D B_m^{-1}$ for either factor. Both conjugates have positive integral entries and determinant one. The first letter of $A_s^*$ is $V$, since it begins with the real lower shear of size $(2M-s)/m\ge1$ followed by a nonnegative product. Likewise $C_t^*$ ends with $U$ from the final shear of size $mM$.

For $A_s$ the ratio of the lower left to lower right entries is
\[
      s+\frac{2M-s}{1+M(2M-s)}\in(s,s+1).
\]
Conjugation divides this ratio by $m$. The last letter of $A_s^*$ is therefore $U$ precisely for $s<m$. For $C_t$ the ratio of lower right to upper right is
\[
      t+\frac{a}{M(a+1)}\in(t,t+1),\qquad a=1+M(2M-t).
\]
Conjugation also divides this ratio by $m$, so $C_t^*$ begins with $U$ precisely for $t<m$. Consequently the output length is
\[
      \ell(A_s^*)+\ell(C_t^*)-
                   \ind_{\{\ind_{\{s<m\}}=\ind_{\{t<m\}}\}}.
\]
Write $D_{st}$ for the vector of output lengths minus six. For $r=m_i$ the mixed difference satisfies
\[
 D_{r-1,r-1}+D_{r,r}-D_{r-1,r}-D_{r,r-1}=-2e_i .
\]
The two separate run counts cancel. Only the threshold at $r$ changes both tests. Since $2\le r\le M$, all four choices are available. This proves the claim without any coprimality hypotheses.
\end{proof}

\section{Conditional densities and denominator fluctuations}

For a fixed prefix, conditional on that prefix under $\lambda$, the density of its remaining tail is
\begin{equation}\label{dens}
 h_y(t)=\frac{1+y}{(1+yt)^2},\qquad y=q_-/q\in[0,1].
\end{equation}
This follows by differentiating the fractional linear action and normalizing. It lies between $1/2$ and $2$ and has bounded derivative in $y$. The next digit $a$ updates $y$ to $1/(a+y)$. Every cylinder of depth $r$ has length at most $C e^{-c r}$ by the denominator recurrence $q_{r+2}\ge 2q_r$.

We record the elementary estimate, with $\gamma(dt)=dt/((1+t)\log 2)$ and $\kappa=\int-\log t\,d\gamma(t)$,
\begin{equation}\label{var}
       \int(\log q_n(x)-n\kappa)^2\,d\lambda(x)\le C n.
\end{equation}
The transfer operator for densities relative to $\gamma$ is
\[
 Kf(t)=\sum_{a\ge1}\frac{1+t}{(a+t)(a+1+t)}f(1/(a+t)).
\]
Its probabilities sum to one, proving invariance by change of variables. Couple the digits at two arguments by the same uniform quantile. Since the digit tail at $j$ is $(1+t)/(1+t+j)$, the resulting inverse-branch point is nonincreasing in $t$. Its mean is $z\sum_{j\ge0}(z+j)^{-2}-1$ for $z=1+t$. The absolute derivative on $[1,2]$ in $z$ is
\[
 \sum_{j\ge0}\frac{z-j}{(j+z)^3}
 \le z^{-2}+(z-1)/(z+1)^3-(3-z)/(3+z)^3\le 1-1/125.
\]
Thus $K$ contracts the Lipschitz seminorm by a fixed factor. For $f(t)=-\log t$, $K f$ is Lipschitz since the derivatives in its defining series are $O(\log(2a)/a^2)$. It follows that $K^r f-\kappa$ tends to zero exponentially in the uniform norm. In the invariant law the covariances of $f\circ T^j$ are therefore absolutely summable, so its centered partial sums have second moments $O(n)$. This transfers to $\lambda$ by bounded density. The derivative formula for $T^n$ gives
\[
  \sum_{j=0}^{n-1}f(T^j x)=\log(q_n+q_{n-1}T^n x)=\log q_n+O(1).
\]
This proves \eqref{var}. The same estimate holds for $\log q_n(\{m_i x\})$ because the fractional multiplication preserves $\lambda$.

\section{Independent cycles and a lattice estimate}\label{loc}

We work with $\mathbb P_0$ equal to $\lambda$ or $\lambda_B$, retaining a fixed input cylinder $[w]$ as an additional event. The empty prefix gives the whole input space. We may assume $\mathbb P_0([w])>0$. We include the decomposition used in \cite{E,C} to make the probability argument self-contained.

\subsection{A decomposition of the digit stream}
Under $\lambda$ the digits can be generated by an initial possibly empty string followed by independent identically distributed nonempty strings, independent also of the initial string. Their lengths have exponential tails. Every singleton $(a)$ has probability $1/(2a(a+1))$ in the common string law. Here are details.

Conditional probabilities of a new digit $a$ are $\int_{[a]}h_y$ by \eqref{dens}. Two histories sharing their last $j$ digits have backward ratios $y$ differing by $O(e^{-cj})$ since $y$ reads the digits in reverse order. Thus the conditional probabilities vary by at most $C e^{-cj}\lambda([a])$. Given the suffix take the infimum of each probability over all finite histories of any length with this suffix, using a start symbol if fewer than $j$ past digits exist. The infima increase on extending the suffix on the left. Their sum is at least $1-C e^{-cj}$. Set $s_j=\max(1/2,1-Ce^{-cj})$ with $s_0=1/2$. For each suffix choose a subprobability $p_j$ of mass $s_j$ below the infima, increasing along every history. Begin with $p_0(a)=\lambda([a])/2$ and allocate the additional mass proportionally to unused capacities. At each position $i\ge0$ draw independently an integer $D_i$ with $\Prob(D_i\le j)=s_j$, using fresh independent randomness to choose digit $i+1$ by the normalized increment $p_{D_i}-p_{D_i-1}$, with $p_{-1}=0$. Zero mass increments are never drawn. Telescoping gives the exact transition law.

Call $i$ a cut if $A_i=\{D_{i+t}\le t\ \forall t\ge0\}$ occurs. Its probability is $p_*=\prod_{t\ge0}s_t>0$. At a cut all subsequent digits can be generated without earlier history. On $A_j$ all events $A_i$ for $i<j$ depend only on the draws before $j$. Hence specifying the first cut at $j$, or the next cut at $j$ after one at $i$, separates into an event on past draws and the event $A_j$ on the future. This also holds if the past digits are specified. The claimed independence follows by iteration. Conditional on $A_0$, the probability of $A_1$ and first digit $a$ is $s_0\lambda([a])$, giving the singleton probabilities.

For completeness $\Prob(A_n\mid A_0)=u_n^*=\prod_{0\le t<n}s_t=p_*+O(e^{-cn})$. The probabilities $f_n$ of the next cut at $n$ given $A_0$ therefore satisfy
\[
           \sum_{n\ge1} f_n z^n =1-\Big(\sum_{n\ge0} u_n^* z^n\Big)^{-1}
\]
by splitting at the next cut. The right side extends analytically across 1 with value 1 and derivative $1/p_*$. Thus the gap is proper with an exponential moment. Indeed all derivatives from the left at 1 are factorial moments by monotone convergence, so the Taylor series just to the right of 1 sums an exponential moment by positivity. By stationarity of cut indicators the first cut is at $n$ with probability $p_*\sum_{j>n}f_j$, obtained by differencing consecutive probabilities of no cuts. These probabilities sum to one and have exponential tails. This proves the decomposition.

\subsection{Regenerations}

At a string boundary after $t$ digits, require $t$ even, $P_t\equiv I\bmod M$ and the next string to be a singleton with digit at least $b$. Begin testing after the initial string, only for $t\ge\max(2,|w|)$. The qualifying boundaries will be called regenerations. Work under $\mathbb P_0$ and record also the event $[w]$. These restrictions concern the initial portion only. At a proposed boundary the earlier strings determine all requirements, including failures at earlier boundaries, except the test on the next string. Thus at every regeneration the future has the same law $\nu$, independent of the past. It starts with a singleton conditioned to have digit at least $b$, followed by ordinary independent strings. The digit marginal of $\nu$ is dominated by $C\lambda$ because it also results from imposing $A_0$ and this singleton requirement in the original construction.

The waiting times in digits have exponential tails. Indeed the attainable pairs of residue and length parity form a group, being a finite submonoid of a group. From any state there is a bounded word returning to the identity and even parity. This word as consecutive singleton strings, followed by a qualifying singleton, has probability bounded below uniformly. Trials on disjoint groups of sufficiently many strings give an exponential waiting tail in string count. For a fresh future one can consume the forced first string before these trials. An exponential moment bound on the total length of a small fixed multiple of the proposed digit horizon in strings gives the claim in digits. Initial restrictions of positive probability affect only constants.

Let the independent cycles between successive regenerations have half-lengths $L$ in the input and $R_i$ in the outputs, using \eqref{join}. The word of each cycle is a loop. For the initial segment the integer part in \eqref{join} may be nonzero. Its output length is still even. Every output length has an exponential tail, since it is at most $C(1+\log q_t)$ at input length $t$. For deterministic $t$ we have $\E_\lambda q_t^\eta\le C_\eta^t$ with $C_\eta\to1$ as $\eta\downarrow0$, by $q_t\le\prod_{j\le t}(1+a_j)$ and \eqref{dens}. Apply Cauchy--Schwarz at each possible length against its exponential tail using domination of $\nu$ and $\mathbb P_0$ by $C\lambda$. This proves the exponential moment claim even though length and digits can be dependent.

We have $\mu=\E L=\E R_i$ for each $i$. To see this, \eqref{var} and Borel--Cantelli at square indices followed by monotonicity give $\log q_n/n\to\kappa>0$ almost surely. This holds simultaneously for the input and outputs under $\mathbb P_0$ by absolute continuity. The denominators agree at regenerations, so the ratios of the accumulated lengths tend to one. The strong law for the cycles proves the assertion.

For one cycle put $D=(R_i-L)_{i=1}^d\in\Z^d$. By Lemma~\ref{ranklem} its support generates $\Z^d$ as a group. In fact every loop can be realized from $\nu$ as consecutive singleton strings followed by another qualifying singleton. Intermediate regenerations just decompose its vector into a sum of cycle vectors. Also $(L,D)=(1,0)$ occurs by the loop $(M,M)$. Thus $\Sigma=\E(DD^{\mathsf T})/\mu$ is positive definite since $\E D=0$.

\subsection{Local estimate for simultaneous regenerations}

Use the same half-length and vector convention $(L_0,D_0)$ for the initial segment. Let $U_w(N,k)$ be the sum over all regenerations of the probabilities that the cumulative pair there is $(N,k)$ and $[w]$ occurs, under $\mathbb P_0$. For $k\in\Z^d$, uniformly,
\begin{equation}\label{U}
 U_w(N,k)=\frac{\mathbb P_0([w])}{\mu}
    \frac{\exp(-k^{\mathsf T}\Sigma^{-1}k/(2N))}
         {(2\pi N)^{d/2}\sqrt{\det\Sigma}}+O_w(N^{-(d+1)/2}).
\end{equation}
Indeed, put
\[
  F(z,t)=\E[z^L e^{i t\cdot D}],\qquad
  G_w(z,t)=\E_{\mathbb P_0}[\ind_{[w]} z^{L_0} e^{i t\cdot D_0}].
\]
Both functions are analytic for $|z|<1+\delta$ and $|\Im t|<\delta$ by the exponential moments. For real $t$ on the torus of periods $2\pi$ the Fourier series in $k$ of $U_w(N,k)$ is $[z^N]G_w/(1-F)$. On $|z|\le1$ the only zero of $1-F$ occurs at $(1,0)$. Every supported monomial must equal one, so $(1,0)$ in the support forces $z=1$, and the spanning property gives $t=0$. Since $\partial_z F(1,0)=\mu$, the nearby simple root in $z$ is
\[
    \zeta(t)=1+\tfrac12 t^{\mathsf T}\Sigma t + O(|t|^3)
\]
by implicit differentiation. In a fixed small neighborhood of $t=0$ the coefficient equals
\[
   \frac{G_w(\zeta(t),t)}{\zeta(t) F_z(\zeta(t),t)}\,\zeta(t)^{-N}
           + O_w(e^{-cN}).
\]
Subtract the corresponding pole with denominator $1-z/\zeta(t)$ and apply Cauchy's bound on a disk of radius greater than one. Such a disk exists uniformly by compactness and isolation of the root. Off the neighborhood the original quotient is analytic on a possibly smaller disk of radius greater than one. Replacing the leading term by $(\mathbb P_0([w])/\mu)\exp(-Nt^{\mathsf T}\Sigma t/2)$ costs $O_w((|t|+N|t|^3)e^{-c N|t|^2})$. Integrating and using Fourier inversion proves \eqref{U}.

\subsection{The end of the observed word}

Let $n=2N+p$, $p=0,1$. Use the last regeneration at input depth $2(N-a)\le n$, incurring an exponentially small error if there is none. Write $r=2a+p$. In a fresh future of law $\nu$ with input $z$, let $\chi_p(a,j)$ be the probability of the following event.
\begin{itemize}
\item The next input cycle has $L>a$, and $T^r z\in B$.
\item For every $i$, the matrix $B_{m_i}P_r(z)B_{m_i}^{-1}$ is a word matrix of length $r-2j_i$, allowing the empty word.
\end{itemize}
These alternatives for $j$ are disjoint by uniqueness, and
\[
             \sum_j(1+|j|)\chi_p(a,j)\ll e^{-c a}.
\]
Indeed the residual lengths are bounded by $C(1+\log q_r(z))$. Use Cauchy--Schwarz, the cycle tail and the second moment bound $O((r+1)^2)$ from \eqref{var} and domination of $\nu$.

On $E_n(v)$ the output prefixes already read have lengths at most $n+2v_i$. Their denominators equal the input denominator at the regeneration, whereas the required final denominators equal $q_n(x)$, strictly larger if $r>0$. For $r=0$ equality of denominators forces equal depths since they exceed one. The integer part is the same at both depths. For a cumulative offset $k$ at that regeneration the remaining output lengths must be $r-2(k_i-v_i)$. Cancelling prefixes in \eqref{eqword} gives the stated matrix requirement with $j=k-v$. Conversely the residual words concatenate to give the event, so
\[
 \mathbb P_0(E_n(v)\cap[w])=
       \sum_{a=0}^N\sum_{j\in\Z^d}U_w(N-a,j+v)\chi_p(a,j)+O_w(e^{-cN}).
\]
Here and below $\mathbb P_0$ is either $\lambda$ or $\lambda_B$. For $a\le N/2$ use \eqref{U}. Replacing the Gaussian at $(N-a,j+v)$ by its value at $(n/2,v)$ costs $O((1+a+|j|)N^{-(d+1)/2})$ uniformly in $v$, by the supremum bounds on its first derivatives. The remaining terms are exponentially small since the regeneration probability at a given depth is at most one. This yields \eqref{point} with a factor $\mathbb P_0([w])$ on its main term and with $\rho$ temporarily replaced by
\[
                     \rho_p=\mu^{-1}\sum_{a,j}\chi_p(a,j).
\]

\subsection{The total mass}

We identify $\rho_p$ directly, avoiding summation of a uniform error over an infinite set. Put $G=\mathrm{SL}_2(\Z/M\Z)$. For any $g\in G$ consider the event
\[
           (gP_n)_{21}=0\bmod M,\qquad T^nx\in B.
\]
Use the regeneration construction with $gP_t=I\bmod M$ in the boundary test. Every state of even parity can be corrected. Indeed modulo $M$, products of two digit matrices include all elementary shears $V_a$ and $U_b$, by choosing the other parameter a multiple of $M$. They generate $G$. For a primitive first column, add a multiple of the second entry to the first to make it a unit, choosing the multiple separately modulo each prime divisor. A lower shear then eliminates the second entry. Diagonal matrices are available because $U_uV_{-u^{-1}}U_u$ has rows $(0,u)$ and $(-u^{-1},0)$, and multiplication by the analogous matrix at $-1$ gives $\operatorname{diag}(u,u^{-1})$. Odd parity is handled by first adding one digit.

Only the initial delay changes for the scalar renewal process. After the last such regeneration, the residual probability for the displayed event and $L>a$ is precisely $\sum_j\chi_p(a,j)$. For $r>0$ this is \eqref{union} applied to the fresh input $z\in B$, so all integer parts vanish. For $r=0$ use the empty words. The renewal mass at pair time $N$ tends to $1/\mu$ with exponentially small error by the pole calculation at frequency zero, with initial mass one. Convolution against the exponentially decreasing residual probabilities gives limit $\rho_p$ under either initial law. This also applies with conditioning on a fixed positive-mass prefix, by starting boundary tests after that prefix. In particular $g=I$ gives the total synchronization probability.

Average over uniform $g$. Its action on the primitive first column of $P_n$ is uniform over all primitive columns by the reduction just given. The fraction having second entry zero is
\[
        \frac{\varphi(M)}{M^2\prod_{p'\mid M}(1-(p')^{-2})}
          =\frac{1}{M\prod_{p'\mid M}(1+1/p')}.
\]
It suffices here to average under $\lambda$. The probability of $T^nx\in B$ tends to $\gamma(B)=\log_2(1+1/b)$ by applying the contraction above to $d\lambda/d\gamma=(1+x)\log 2$. Hence $\rho_0=\rho_1=\rho$. This proves \eqref{point}. On compact boxes of $v/\sqrt n$, Riemann summation gives the Gaussian law times $\rho$. The total masses converge to $\rho$, which proves tightness and the conditional limit in Theorem~\ref{main}.

\section{How often the tails can be synchronized}\label{path}

\begin{thm}[Density and paths]\label{paths}
Write $\mathcal J(x)$ for the set of positive input times admitting any offset, and $v_n$ for the successful offset at those times. Then for almost every $x$,
\[
                 \frac{\#(\mathcal J(x)\cap[1,N])}{N}\longrightarrow\rho .
\]
Interpolate linearly through $(0,0)$ and the points $(n,v_n)$ with $n\in\mathcal J(x)$ to form a continuous path $V$. Under $\lambda$, the paths $V(Nt)/\sqrt N$, $0\le t\le1$, converge in distribution for the uniform norm to Brownian motion of covariance matrix $\Sigma/2$ per unit time.
\end{thm}
\begin{proof}
Use the regenerations of Section~\ref{loc} with no prefix condition. Each regeneration boundary from the end of the initial segment onward is a successful time. Between successive boundaries count successes including the left boundary and excluding the right. By \eqref{union}, the identity residue at the left endpoint means that all tests involve only the digits of that cycle, including the test on the digit after each candidate time. Thus the rewards are independent and identically distributed and bounded by the cycle lengths $2L$. By the strong law, the density converges almost surely to the ratio of the two means. The incomplete cycle is negligible since the maximum of the first $N+1$ cycle lengths is $O(\log N)$ almost surely by the exponential tail and Borel--Cantelli. Taking expectations by bounded convergence and using the single-time limit identifies this ratio with $\rho$.

The offsets at cycle boundaries change by the independent vectors $D$, of mean zero and covariance $\mu\Sigma$. Inside one cycle the change from the starting offset in coordinate $i$ is bounded in absolute value by $L+R_i$, since both input and output depths increase between successive successes by denominator comparison. The same bound holds on the intervening line segments. The maximum over the first $N+1$ cycles of these bounds is again $O(\log N)$ almost surely. The initial segment has finite length and offsets almost surely.

To see the path convergence, interpolate the partial sums of $D$ at times $j/N$ and divide by $\sqrt N$. These paths converge on $[0,1]$ to Brownian motion of covariance $\mu\Sigma$. For finite-dimensional distributions this follows by the multivariate central limit theorem on disjoint increments. For tightness, expansion of fourth moments using independence and centering bounds the fourth moment of a sum of $k$ terms by $Ck^2$. The interpolated increments therefore have fourth moments at most $C|t-s|^2$, using linearity within a mesh interval for distances below $1/N$ and splitting at a mesh point if needed. The probability of any dyadic increment of level $j$ exceeding $2^{-j/8}$ is $O(2^{-j/2})$ by summation. Chaining successive dyadic approximations gives the required uniform modulus in probability.

The number of completed cycles by time $Nt$, divided by $N$, converges uniformly to $t/(2\mu)$ by the strong law and monotonicity. Substitution of this random time in the partial sums makes a vanishing difference in probability from substitution of its deterministic limit, by the modulus estimate. This needs no independence of $D$ and $L$. The within-cycle bound now proves the path limit.
\end{proof}

For $m_i=2,3,4$ the density is $\log_2(5/4)/24$, about $1.34\%$. Almost surely only finitely many of these successful depths have zero shift. The shift at a given successful depth and the best opportunities over a long interval are different statistics.

\section{Arbitrary sets of times and offsets}\label{cap}

Put $\alpha=d/2$, and write $\|\,\cdot\,\|$ for the maximum norm. A site is a pair $s=(n,v)$ with $n\ge1$ and $v\in\Z^d$. For sites $s=(n,v)$ and $t=(l,w)$ define the symmetric kernel
\[
 K(s,t)=
 \begin{cases}
   \ind_{\{v=w\}} & n=l,\\
   \lambda_B(E_{l-n}(w-v)) & n<l,\\
   K(t,s)& n>l .
 \end{cases}
\]
For a finite nonempty set $F$ of sites put
\[
 \mathcal C(F)=
    \bigg(\min_{\eta}\sum_{s,t\in F}\eta(s)\eta(t)K(s,t)\bigg)^{-1}
\]
where $\eta$ ranges over probability measures on $F$. Put $\mathcal C(\varnothing)=0$.

\begin{thm}[Capacity test]\label{capthm}
Fix any set $\mathcal A$ of sites with $\|v\|\le D\sqrt n$ for some finite $D$. Let $F_j$ be its part with $2^j\le n<2^{j+1}$. Then
\[
  \lambda\{x:x\in E_n(v)\text{ for infinitely many }(n,v)\in\mathcal A\}
   =\begin{cases}
        1 & \sum_j 2^{-j\alpha}\mathcal C(F_j)=\infty,\\
        0 & \text{otherwise}.
     \end{cases}
\]
\end{thm}
\begin{proof}
At a hit $(n,v)$ with $n\ge2$, conditioning on the prefix and on this hit leaves the input tail $T^n x$ with a density between $1/4$ and $4$ relative to $\lambda_B$, by \eqref{dens}. The fact that this was the first hit in a test creates no additional restriction, since the prefix decides all earlier hits. On this event
\[
      \ind_{E_l(w)}(x)=\ind_{E_{l-n}(w-v)}(T^n x),\qquad l>n .
\]
Indeed the outputs at the hit equal $m_iT^nx\in(0,1)$, so iteration gives the identity when all depth increments are positive. Otherwise the later hit is impossible since $q_l>q_n$ and output denominators cannot decrease. Hence the conditional chance of the later hit is comparable to $K(s,t)$, including when both are zero. Different offsets at the same time are disjoint.

Let $F$ be any such finite set of sites with $N\le n<2N$ and $H(F)$ the event of at least one hit. Under $\lambda$ or $\lambda$ conditioned on any fixed initial cylinder, for all sufficiently large $N$ we have
\begin{equation}\label{block}
                   \Prob(H(F))\asymp N^{-\alpha}\mathcal C(F).
\end{equation}
Constants are independent of the cylinder, though the starting threshold may depend on it. Each single-site probability is between constant multiples of $N^{-\alpha}$ by \eqref{point}. For the lower bound use a minimizing $\eta$ on nonempty $F$ and $Z=\sum_{s\in F}\eta(s)\ind_{E_s}$, writing $E_s=E_n(v)$. The mean is comparable to $N^{-\alpha}$ and the second moment is at most $C N^{-\alpha}/\mathcal C(F)$ by conditioning at the earlier hit. Apply Cauchy--Schwarz.

For the upper bound, take $\eta$ to be the conditional law of the first hit given $H(F)$, assuming this event has positive probability. The same weighted sum has mean at most $C N^{-\alpha}$. Conditioning on the first hit instead gives a lower bound
\[
  c\,\Prob(H(F))\left(\sum_s\eta(s)^2+
               \sum_{n<l}\eta(n,v)\eta(l,w)K((n,v),(l,w))\right),
\]
where the second sum runs over all site pairs of increasing time. This is at least $c\,\Prob(H(F))/(2\mathcal C(F))$. The upper bound also holds after conditioning on a first hit at time at most $N/2$ in an earlier block, since each single-site chance remains $O(N^{-\alpha})$ by \eqref{point} under $\lambda_B$, and the subsequent restart argument is unchanged.

If the series converges, \eqref{block} and Borel--Cantelli suffice. Otherwise restrict to one parity of $j$ along which the series diverges. Conditional on any fixed initial cylinder, the joint chance of two sufficiently late distinct retained blocks having hits is bounded above by a constant times the product of their individual probabilities, by the conditional upper bound just proved. The constants are independent of the cylinder. Apply Cauchy--Schwarz to the sum of block indicators on a finite tail interval with mean at least one. Its second moment is at most the mean plus a constant times its square. Thus the conditional probability of infinitely many hits is bounded below by a uniform positive constant by passing to limits of tails. Since cylinder partitions generate the input, martingale convergence forces this probability to be one almost surely.
\end{proof}

\section{The cost of shifting the digit times}

For one prescribed offset per time, the uniform measure over the $N$ sites in $[N,2N)$ has energy
\[
      O\left(N^{-1}\sum_{l=0}^N(1+l)^{-d/2}\right)
\]
by the uniform upper estimate in Theorem~\ref{main}. Hence the capacity series dominates a positive constant per block for $d=1$ and a constant times $1/j$ for $d=2$. This proves the first assertion of Theorem~\ref{tube}.

Now let $d\ge3$. At each time $n$ in $[N,2N)$ allow all shifts within $R-1$ of $c(n)$ for an integer $1\le R\le1+\sqrt{2N}$. Write $F$ for the resulting set. We claim
\begin{equation}\label{tubeprob}
     \lambda(H(F))\asymp (R/\sqrt N)^{d-2}.
\end{equation}
The expected number of hits in the block is comparable to $NR^d N^{-d/2}$ by \eqref{point}, since $\|c(n)\|=O(\sqrt n)$. Given a first hit, the conditional expected number including that hit is at most
\[
   1+C\sum_{l=1}^\infty \min(1,R^d l^{-d/2})\ll R^2 .
\]
This follows from the restart identity, disjointness and the uniform local bound, splitting the sum at $R^2$. Division gives the lower bound.

For the converse, after a first hit $(n,v)$ look at times $n+l$ with $C_0R^2\le l\le 2C_0R^2$, for a sufficiently large fixed integer $C_0$. At each time allow the shifts $v+w$ with $\|w\|\le R$. Each has conditional probability at least $c l^{-d/2}$ by the restart identity and \eqref{point}, taking $C_0$ large enough also for $R=1$. Thus the conditional expected number of these hits is at least $c' R^2$. They lie in the deterministic enlarged set of times from $N$ through $2N+2C_0R^2$ and shifts at distance at most $(2+A\sqrt{2C_0})R$ from the current center. Its unconditional expected count is $O(NR^dN^{-d/2})$. Comparing proves \eqref{tubeprob}.

On a dyadic block use $R=1+r_N$ for the lower bound and $R=1+r_{2N}$ for the upper bound. These choices give series with identical convergence by shifting the index. Apply \eqref{block} and Theorem~\ref{capthm} to conclude Theorem~\ref{tube}.

\paragraph{Interpretation.}
The exponent $d-2$ reflects the order $R^2$ of the expected number of nearby hits after a first one, measured in an enlarged window. Summing single-time probabilities alone loses that factor. For example, with $d=3$ and $\beta=2$ the individual probabilities sum to infinity, yet almost every input eventually has no such synchronizations. The tests in the accompanying archive check finite arithmetic identities. The limit statements use the arguments above.

\end{document}